\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{newtxtext}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}\usepackage{newtxmath,bm}
\usepackage{booktabs,array,microtype}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Near-Null Limits and Contact Distributions for Maxwell Composite Operators},pdfauthor={Sun Zhenyu}}
\usepackage{aliascnt}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Npol}{\mathfrak n}
\newcommand{\Lop}{\mathscr L}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Ical}{\mathcal I}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[1]
\title{\bfseries Near-Null Limits and Contact Distributions\\[0.25em]
for Maxwell Composite Operators}
\author{Sun Zhenyu\thanks{Corresponding author:
\href{mailto:sunzhenyu@neuq.edu.cn}{\texttt{sunzhenyu@neuq.edu.cn}}.}\\[0.3em]
{\small School of Mathematics and Statistics,}\\
{\small Northeastern University at Qinhuangdao,}\\
{\small Qinhuangdao, 066004, China}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We investigate the simultaneous near-null, longitudinal-continuum, and
ultraviolet limits of four-point correlation functions of quadratic composite
operators in Maxwell theory. Taking the external momenta to be collinear and
spacelike, we weight each loop integral by a smooth test function of the routed
longitudinal momentum. All three connected Wick contraction cycles are
generated from a common Gaussian source functional and regulated by a cutoff on
the total proper time. For the resulting integrals restricted to a fixed
ultraviolet proper-time interval, we establish the uniform bound
\[
\left|\Ical_{\delta,M}^{\epsilon}[\phi]
      -\Ical_{0,\infty}^{\epsilon}[\phi]\right|
\le C\|\phi\|_{C_b^8}
\left(\delta\epsilon^{-3}+M^{-2}\delta^{-3}\epsilon^{-1}\right),
\]
where $\delta$ denotes the dimensionless near-null tilt parameter and $M$
specifies the longitudinal lattice resolution. This estimate determines the
joint scaling regimes under which a universal counterterm subtraction yields an
identical renormalized finite part. We further show that the longitudinal
logarithmic divergence of the alternating chiral cycle is governed by the
measure $8\one_{(0,1)}\dd\xi+3\delta_0+3\delta_1$, whereas each of the other
two cycles contributes $8\one_{(0,2)}\dd\xi$. These distributional
coefficients emerge from the complete covariant numerators, including the
instantaneous longitudinal terms. Finally, for the alternating cycle and any
smooth compactly supported test function coinciding with $\xi^2$ in a
neighborhood of $[0,1]$, the critical trajectory $\delta=c\epsilon^3$ with
$M^2\delta^3\epsilon\to\infty$ leaves a finite discrepancy of $30c$,
demonstrating the sharpness of the tilt scaling. The
proof combines exact Gaussian moment reductions, whole-line quadrature error
bounds, and an explicit evaluation of boundary jets.
\end{abstract}
\medskip

\section{Introduction}\label{sec:intro}
Deforming a quantization surface from spacelike to null alters the analytic
structure of constrained gauge-field components. While transverse propagation
smoothly approaches a light-front kernel, longitudinal degrees of freedom tend
to concentrate at equal light-front time. For composite operators, taking these
limits also entails evaluating propagator derivatives and distributional
products along partial coincidence diagonals. A consistent comparison between
the spacelike and light-front formulations therefore requires both a common
distributional extension of the field-strength covariance and a uniform
treatment of the ultraviolet regime.

The sensitivity of near-null limits to compactification and longitudinal zero
modes is already evident in perturbative scalar field theories. Hellerman and
Polchinski analyzed the singular behavior arising in the lightlike
compactification limit \cite{HellermanPolchinski1999}, while Harindranath,
Martinovi\v{c}, and Vary systematically compared near-null spacelike
quantization, infinite-momentum frame calculations, and quantization formulated
directly on the light front \cite{Harindranath2000}. For gauge theories,
eliminating constrained components in the presence of external sources yields
the bridge identities established by Bassetto and De Pol
\cite{BassettoDePol2007}, and the renormalization of composite operators in
light-cone gauge was investigated by Acerbi and Bassetto
\cite{AcerbiBassetto1994}. Collectively, these studies underscore the critical
role played by constrained fields and boundary data when relating distinct
gauge-field representations.

In four-dimensional gauge theories, position-dependent gauge and theta
couplings naturally organize scalar and pseudoscalar composite insertions
within a single quadratic source functional. Osborn computed the resulting
one-loop effective action and local Weyl anomaly response \cite{Osborn2003},
and the corresponding short-distance expansions can be systematically expressed
in terms of heat-kernel coefficients \cite{Vassilevich2003}. In the present
work, we refine this probe by inserting a smooth weight $\phi(k/P)$ prior to
integrating or summing over the longitudinal loop momentum $k$, where $P>0$
denotes the external longitudinal momentum scale and the routing cut defining
$k$ is fixed for each contraction cycle. The resulting linear functional
resolves longitudinal endpoint contributions that would otherwise be merged in
the unweighted case $\phi=1$.

Specifically, we consider $d_G=N^2-1$ independent Maxwell fields and the
quadratic composite operators constructed from their self-dual and
anti-self-dual field strengths. Because all insertions enter quadratically via
external sources, the four-point correlation function is given by an exact
Gaussian cumulant. We choose collinear external momenta $p,-p,p,-p$ with
$p^2>0$. The three connected Wick cycles are regulated by a common lower cutoff
$\epsilon$ on the total proper time, with the upper cutoff normalized to unity
in units of $p^2$. The remaining deformation parameters are the dimensionless
tilt $\delta$ of the quantization surface and the longitudinal lattice
resolution $M$.

Our first main result is the uniform error estimate
\begin{equation}\label{eq:introbound}
\left|\Ical_{\delta,M}^{\epsilon}[\phi]
-\Ical_{0,\infty}^{\epsilon}[\phi]\right|
\le C\|\phi\|_{C_b^8}
\left(\delta\epsilon^{-3}+M^{-2}\delta^{-3}\epsilon^{-1}\right),
\end{equation}
where the normalized ultraviolet integrals $\Ical$ are defined in
\cref{def:amplitudes}. Theorem~\ref{thm:joint} establishes this bound for a
general class of polynomial numerators encompassing all three Maxwell Wick
cycles. In particular, choosing the scaling trajectory $\delta=\epsilon^4$ and
$M\ge\epsilon^{-7}$ yields an $O(\epsilon)$ discrepancy. Consequently,
applying a common power-law and logarithmic counterterm subtraction produces the
exact same renormalized ultraviolet finite part in both formulations. Along
such trajectories, the physical spatial circumference diverges, corresponding
to a decompactifying near-null limit.

Our second main result characterizes the longitudinal logarithmic divergence
as an explicit distribution. For the alternating chiral cycle, we find
\begin{equation}\label{eq:introres}
\mathfrak R_{\mathrm a}
=8\one_{(0,1)}\dd\xi+3\delta_0+3\delta_1,
\end{equation}
whereas each of the two contact cycles yields $8\one_{(0,2)}\dd\xi$. In the
alternating cycle, the two endpoint Dirac masses originate from the third
derivatives of a fourth-order differential coefficient possessing cubic zeros
at $\xi=0$ and $\xi=1$. In the contact cycles, by contrast, integration by
parts over the two adjacent Feynman-parameter subdomains generates equal and
opposite first-derivative boundary terms at their interface $\xi=1$. Thus,
all three logarithmic coefficients collapse to positive Radon measures, even
though the raw Gaussian reduction involves test-function derivatives up to
fourth order.

Our third result pinpoints the critical scaling regime at which the
renormalized finite part of the alternating cycle becomes path-dependent.
An exact evaluation of its second longitudinal moment reveals a leading discrepancy proportional to
$30\delta\epsilon^{-3}$. Using a Gaussian tail localization estimate, we
extend this result to any test function in $C_c^\infty(\R)$ that coincides with
$\xi^2$ on a neighborhood of $[0,1]$. Along the critical trajectory
$\delta=c\epsilon^3$ with $M^2\delta^3\epsilon\to\infty$, the limiting finite
part of this cycle shifts by $30c$. This explicit
counterexample confirms that the $\delta\epsilon^{-3}$ tilt scaling in
\cref{eq:introbound} is sharp within the stated test-function space.

Throughout our analysis, the finite-tilt covariance is defined via Feynman
analytic continuation from spacelike slices, thereby retaining longitudinal
zero modes with nonvanishing transverse momentum. The comparison of weighted
loop integrals is performed on a fixed ultraviolet proper-time interval, where
the Gaussian integrands remain regular at vanishing loop momentum. Prescribing
characteristic initial data for null \emph{gauge potentials}—such as those
underlying the Mandelstam--Leibbrandt prescription
\cite{McCartorRobertson1995}—constitutes a distinct boundary-value problem not
addressed here. Rather, our results provide rigorous distributional matching
conditions for light-front and worldsheet ribbon-graph representations of
Maxwell composite insertions, including frameworks motivated by planar gauge
theory \cite{Thorn2002}.

The remainder of the paper is organized as follows. Section~\ref{sec:sources}
establishes the source functional, normal-ordering conventions, and contact
propagators. Section~\ref{sec:tilt} constructs the finite-tilt covariance and
analyzes its near-null limiting kernels. Section~\ref{sec:marked} derives the
longitudinally weighted four-point integrals via Gaussian differential
operators. The uniform convergence bound and universal subtraction are proved
in \cref{sec:joint}, while the distributional logarithmic coefficients and path
dependence are established in \cref{sec:residues,sec:subtraction},
respectively. Explicit polynomial coefficients, general Euclidean finite parts,
and determinant identities are collected in the appendices.

\section{Maxwell sources and longitudinal reduction}\label{sec:sources}
\subsection{Source normalization and contact propagators}
In four-dimensional Euclidean space, we consider the free Maxwell action for
$d_G$ decoupled gauge fields,
\begin{equation}\label{eq:S0}
S_0=\frac14\sum_{A=1}^{d_G}\int_{\R^4}
F^A_{\mu\nu}F^A_{\mu\nu}\,\dd^4x,
\qquad
F^A_{\mu\nu}=\partial_\mu A^A_\nu-\partial_\nu A^A_\mu.
\end{equation}
Endowing the space of two-forms with the pointwise inner product
$\pair{F}{G}=\frac12F_{\mu\nu}G_{\mu\nu}$, we introduce the chiral Hodge
projectors $P_\pm=(1\pm *)/2$ and choose orthonormal bases within the
corresponding three-dimensional self-dual and anti-self-dual eigenspaces.
Denoting the projected field-strength components in these bases by
$f^A_{\pm,a}$, we define the normalized chiral composite operators
\begin{equation}\label{eq:operators}
\mathcal O_\pm(x)=\frac1{\sqrt{6d_G}}
:\!\sum_{A=1}^{d_G}\sum_{a=1}^3(f^A_{\pm,a}(x))^2\!:\ .
\end{equation}
Here normal ordering subtracts the vacuum self-contraction within each
individual composite insertion while leaving Wick contractions between distinct
insertions—including their distributional extensions to coincident points—unchanged.

Given external sources $J_\pm$, we set $j_\pm=J_\pm/\sqrt{6d_G}$ and consider
the connected generating functional
\begin{equation}\label{eq:generating}
W[J_+,J_-]=\log\left\langle
\exp\int(J_+\mathcal O_++J_-\mathcal O_-)\,\dd^4x
\right\rangle_0.
\end{equation}
Combining the free action with the composite insertions yields the
source-dependent quadratic action
\begin{equation}\label{eq:sourceaction}
S[f,\vartheta]=\frac14\sum_A\int
\left(f F^A_{\mu\nu}F^A_{\mu\nu}
+\vartheta F^A_{\mu\nu}(*F^A)_{\mu\nu}\right)\dd^4x,
\quad
f=1-j_+-j_-,\quad\vartheta=j_--j_+.
\end{equation}
Correlation functions are obtained by differentiating with respect to the
sources at $f=1$ and $\vartheta=0$. Subtracting a term linear in the sources
implements the normal ordering in \eqref{eq:operators} and has a vanishing
fourth functional variation. For sufficiently small real sources satisfying
$f>|\vartheta|$, the quadratic form in \eqref{eq:sourceaction} remains positive
definite upon gauge fixing. Here $\vartheta$ acts as a real Euclidean source;
analytic continuation to Lorentzian signature introduces the standard factor of
$\ii$ in front of the topological density.

A unified distributional extension of the field-strength two-point function is
obtained by applying two exterior derivatives to the Feynman-gauge potential
propagator
\begin{equation}\label{eq:potential}
D(x)=\frac1{4\pi^2|x|^2}
=\frac1{4\pi^2}\int_0^\infty e^{-\sigma|x|^2}\,\dd\sigma.
\end{equation}
Acting on the six-dimensional space of two-forms, let $X_x=x\wedge\iota_x$.
The resulting field-strength covariance density with respect to inverse proper
time $\sigma$ takes the form
\begin{equation}\label{eq:curlheat}
\mathcal C_\sigma(x)
=\frac{e^{-\sigma|x|^2}}{\pi^2}\left(\sigma I_6-\sigma^2X_x\right).
\end{equation}
Invoking the algebraic two-form identity
$P_\pm X_xP_\pm=|x|^2P_\pm/2$, we find that the same-chirality projections are
exact $\sigma$-derivatives:
\begin{equation}\label{eq:selfcontact}
P_\pm\mathcal C_{\sigma}P_\pm
=\frac12\partial_\sigma\delta_\sigma(x)P_\pm,
\qquad
\delta_\sigma(x)=\frac{\sigma^2}{\pi^2}e^{-\sigma|x|^2}.
\end{equation}
Because $\delta_\sigma\to\delta^{(4)}$ as $\sigma\to\infty$ and
$\delta_\sigma\to0$ as $\sigma\to0$ in the sense of distributions, integrating
over $\sigma\in(0,\infty)$ yields the pure contact relation
\begin{equation}\label{eq:selfcontactfull}
P_\pm\langle FF\rangle P_\pm
=\frac12\delta^{(4)}(x)P_\pm.
\end{equation}
Notably, although the same-chirality field-strength correlator vanishes
identically at separated points, it acquires a nonvanishing local contact term
under proper-time regularization.

For the connected four-point function of $\mathcal O_+(x_1)$,
$\mathcal O_-(x_2)$, $\mathcal O_+(x_3)$, and $\mathcal O_-(x_4)$, the Wick
contractions organize into three unoriented four-cycles, each comprising
sixteen equivalent slot pairings. Two of these cycles contain one
same-chirality contraction of each sign; we refer to them as the \emph{contact
cycles}, and to the remaining cycle with strictly alternating chiralities along
its edges as the \emph{alternating cycle}. Away from full coincidence
($x_1\neq x_2$), the sum of the two contact cycles reduces in position space to
\begin{equation}\label{eq:doublecontact}
\frac{2}{3\pi^4d_G}\,
\delta^{(4)}(x_1-x_3)\delta^{(4)}(x_2-x_4)
\frac1{|x_1-x_2|^8}.
\end{equation}
Extending this expression across the remaining coincidence diagonal $x_1=x_2$
requires an ultraviolet renormalization prescription. For instance, the
differential renormalization extension
\begin{equation}\label{eq:diffextension}
[|x|^{-8}]_\mu
=-\frac1{768}\Box^3
\left(\frac{\log(\mu^2|x|^2)}{|x|^2}\right)
\end{equation}
exhibits the scale variation
$\mu\partial_\mu[|x|^{-8}]_\mu
=\pi^2\Box^2\delta^{(4)}(x)/96$.
Such distributional extensions and the associated local counterterm ambiguities
are standard features of composite-operator renormalization in position space
\cite{BrunettiFredenhagen2000}. In our momentum-space analysis below, imposing
a single cutoff on the total proper time automatically supplies a consistent
common extension across all reduced polarization channels.

\subsection{Longitudinal elimination}
In strict light-front coordinates with metric
$\dd s^2=-2\dd x^+\dd x^-+\dd x_\perp^2$, we restrict attention to the nonzero
longitudinal momentum sector where the light-cone gauge condition $A_-=0$ is
admissible. In this sector, the constrained component $a\equiv A_+$ enters the
source-dependent action quadratically:
\begin{equation}\label{eq:gaussblock}
S=S_\perp+\frac12(a,K_fa)+(a,\mathcal J),
\qquad K_f=-\partial_-f\partial_-.
\end{equation}
Performing the Gaussian functional integral over $a$ generates both the
nonlocal Schur-complement interaction $-\frac12(\mathcal J,K_f^{-1}\mathcal J)$
and the functional determinant factor $(\det{}'K_f)^{-d_G/2}$. Crucially, the
external sources embedded in $f$ and $\mathcal J$ are retained prior to
integrating out $a$; this is the structural mechanism underlying
source-retaining bridge identities \cite{BassettoDePol2007}.

When the longitudinal coordinate $x^-$ is compactified on a circle, the
zero-mean Green's operator $G_f=K_f^{-1}$ can be written down explicitly. Let
$\mathsf P$ denote the orthogonal projection onto zero-mean functions on the
longitudinal circle, and let $\mathsf T=\partial_-^{-1}$ denote the unique
zero-mean antiderivative on that subspace. For a strictly positive profile
$f>0$, we set $w=f^{-1}$. The periodic inverse on the zero-mean subspace is
then given by
\begin{equation}\label{eq:periodicinverse}
G_f=-\mathsf T
\left(w-\frac{|w\rangle\langle w|}{\int w}\right)\mathsf T,
\qquad K_fG_f=G_fK_f=\mathsf P.
\end{equation}
To verify \eqref{eq:periodicinverse}, take any zero-mean source $J$ and set
$u=\mathsf TJ$. Integrating $-\partial_-(fa')=J$ once yields $fa'=-u+C$, where
periodicity of $a$ fixes the integration constant to be
$C=(\int wu)/(\int w)$. Pairing with $J$ then gives the quadratic form
\begin{equation}
(J,G_fJ)=\int wu^2-\frac{(\int wu)^2}{\int w}.
\end{equation}
The spatially constant $A_+$ mode imposes a separate global Gauss constraint,
and periodic gauge transformations likewise leave the longitudinal zero mode of
$A_-$ invariant. Equation~\eqref{eq:periodicinverse} characterizes the inverse
within the nonzero longitudinal sector and does not eliminate those global
degrees of freedom.

The fourth-order source expansion of the full block determinant—including the
purely longitudinal contraction cycle—is detailed in \cref{app:determinant}.
All resulting terms inherit the common proper-time measure introduced below.

\subsection{Polarization completeness and proper-time regularization}
For any four-momentum $p$ with nonvanishing longitudinal component $p^+$, we
define two off-shell transverse polarization vectors together with the null
gauge vector $n$:
\begin{equation}
E_i(p)=\left(0,\frac{p_i}{p^+},\delta_{i1},\delta_{i2}\right)^t,
\qquad n=(0,1,0,0)^t,
\qquad \mathbb B(p)=(E_1(p),E_2(p),n/p^+).
\end{equation}
Setting $\widehat D(p)=\diag((p^2)^{-1},(p^2)^{-1},1)$, a direct algebraic
computation yields the completeness relation
\begin{equation}\label{eq:complete}
\mathbb B(p)\widehat D(p)\mathbb B(-p)^t
=\frac{g^{-1}}{p^2}
-\frac{pn^t+np^t}{p^2(p\cdot n)}.
\end{equation}
Here the first two diagonal entries of $\widehat D(p)$ correspond to the two
propagating transverse polarizations, while the third entry represents the
instantaneous longitudinal Coulomb flux, with its $(p^+)^{-2}$ weight absorbed
into $\mathbb B(p)$ and $\mathbb B(-p)^t$. Note that the third column of
$\mathbb B(p)$ reverses sign under $p\mapsto-p$.

Up to the overall normalization already absorbed into \cref{eq:operators}, the
scalar source vertex tensor reads
\begin{equation}
V_f(p,r)_{\mu\nu}=(p\cdot r)g_{\mu\nu}-r_\mu p_\nu,
\end{equation}
while for the pseudoscalar vertex tensor we adopt the bilinear convention
\begin{equation}
 u^\mu V_{\vartheta}(p,r)_{\mu\nu}v^\nu
 =\frac14\varepsilon^{\alpha\beta\gamma\lambda}
 F(p,u)_{\alpha\beta}F(r,v)_{\gamma\lambda},
 \quad F(p,u)_{\alpha\beta}=p_\alpha u_\beta-p_\beta u_\alpha,
\end{equation}
with $\varepsilon^{+-12}=1$. Because both vertex tensors are manifestly
transverse to the incoming and outgoing leg momenta ($p^\mu V_{\mu\nu}=0$ and
$V_{\mu\nu}r^\nu=0$), the longitudinal gauge remainder proportional to $p_\mu
n_\nu+n_\mu p_\nu$ in \cref{eq:complete} drops out identically upon contracting
successive vertices around a loop. Consequently, tracing over the two
transverse polarization channels and the third instantaneous flux channel
reproduces the full covariant numerator trace whenever $p^+\neq0$ on every
internal edge.

Upon Wick rotation to Euclidean proper time $\ell>0$, the common three-channel
edge density takes the form
\begin{equation}\label{eq:properthree}
\widehat D(\ell,p)
=e^{-\ell p^2}\diag(1,1,p^2),\qquad \ell>0,
\end{equation}
and ultraviolet regularization is implemented by restricting the total proper
time $T=\sum_e\ell_e$. Although the identity
$\int_0^\infty p^2e^{-\ell p^2}\dd\ell=1$ recovers the unregularized
instantaneous contact factor in the formal limit, at any finite cutoff on the
total proper time the third channel must be kept in the exponential form of
\cref{eq:properthree}. Replacing the third entry by a bare constant prior to
regularization while cutting off only the transverse propagators would spoil
covariance and alter the regulated amplitude. Equivalently, in the
Schur-complement expansion \cref{eq:schurfour}, every effective vertex retains
the proper-time parameters of the underlying instantaneous edges rather than
assigning a reduced cutoff after edge contraction.

Finally, the extension of the integrand across $p^+=0$ is uniquely fixed by the
finite-tilt field-strength covariance constructed in \cref{sec:tilt}.

\section{Near-null covariance and propagation}\label{sec:tilt}
\subsection{Spacelike slices approaching a null surface}
To interpolate smoothly between spacelike and light-front quantization, we
introduce the tilted coordinates
\begin{equation}\label{eq:tiltedcoords}
t=x^++\frac{\eta^2}{2}x^-,\qquad s=x^-,\qquad
\dd s_{\mathrm{metric}}^2=-2\dd t\dd s+\eta^2\dd s^2+\dd x_\perp^2,
\qquad \eta>0.
\end{equation}
When the longitudinal coordinate $s$ is identified with period $L_-$, the
constant-$t$ hypersurfaces are spacelike cylinders of physical circumference
$\eta L_-$. The linear coordinate transformation
\begin{equation}
T_{\mathrm{cart}}=t/\eta,\qquad
X_{\mathrm{cart}}=\eta s-t/\eta
\end{equation}
brings the metric into standard Minkowski form. Crucially, the Feynman
$\ii0^+$ continuation is defined with respect to the timelike coordinate
$T_{\mathrm{cart}}$ at finite $\eta>0$ prior to taking the near-null limit
$\eta\downarrow0$. This ordering of limits is essential when analyzing
compactified longitudinal modes \cite{HellermanPolchinski1999,Harindranath2000}.

Rotating the transverse plane so that the momentum lies along $x^1$, we adopt
the Fourier convention $\exp(-\ii\omega t-\ii k s+\ii\kappa x^1)$, for which
the quadratic Lorentz invariant reads
\begin{equation}\label{eq:invariant}
p^2=\kappa^2-2k\omega-\eta^2\omega^2.
\end{equation}
In Lorentzian signature, we write the source action as
$-\frac14\int(fF^2+\vartheta_{\mathrm L}F\widetilde F)$, where
$\vartheta_{\mathrm L}$ is the analytic continuation of the Euclidean
pseudoscalar source in \cref{eq:sourceaction}, including its Wick-rotation
factor. The covariance relations below are evaluated at zero sources; overall
factors of $\ii$ associated with the Feynman measure are suppressed.

\subsection{Nonzero and zero longitudinal modes}
For modes with nonzero longitudinal momentum $k\ne0$, we impose the gauge
condition $A_s=0$. Restricted to the remaining components $(A_t,A_1,A_2)$, the
kinetic Hessian matrix is given by
\begin{equation}\label{eq:Kn}
\mathbb K_{\eta,k}=
\begin{pmatrix}
k^2+\eta^2\kappa^2&\kappa(k+\eta^2\omega)&0\\
\kappa(k+\eta^2\omega)&2k\omega+\eta^2\omega^2&0\\
0&0&-p^2
\end{pmatrix},
\quad \det\mathbb K_{\eta,k}=k^2(p^2)^2.
\end{equation}
For the longitudinal zero mode $k=0$ at nonvanishing transverse momentum
$\kappa\ne0$, the gauge $A_s=0$ becomes degenerate; we instead impose the
transverse Coulomb gauge $A_1=0$ and retain the components $(A_t,A_s,A_2)$.
The resulting kinetic matrix and its inverse are
\begin{align}
\mathbb K_{\eta,0}
&=\begin{pmatrix}
\eta^2\kappa^2&\kappa^2&0\\
\kappa^2&\omega^2&0\\
0&0&\eta^2\omega^2-\kappa^2
\end{pmatrix},\label{eq:Kzero}\\
\mathbb K_{\eta,0}^{-1}
&=\begin{pmatrix}
-\omega^2/(\kappa^2Q_\eta)&1/Q_\eta&0\\
1/Q_\eta&-\eta^2/Q_\eta&0\\
0&0&-1/Q_\eta
\end{pmatrix},\qquad Q_\eta=\kappa^2-\eta^2\omega^2,
\label{eq:Kzeroinv}
\end{align}
with determinant $\det\mathbb K_{\eta,0}=\kappa^2Q_\eta^2$.

\begin{proposition}[Common field-strength covariance]\label{prop:covariance}
Let $\mathbb C(p)$ denote the $6\times4$ exterior derivative matrix in momentum
space, with entries
$\mathbb C(p)_{(\mu\nu),a}=p_\mu\delta_{\nu a}-p_\nu\delta_{\mu a}$. Let
$D_{\mathrm{red}}$ denote the $4\times4$ potential propagator obtained by
embedding the $3\times3$ inverse of either \cref{eq:Kn} (for $k\ne0$) or
\cref{eq:Kzero} (for $k=0,\kappa\ne0$) into the four-component potential space.
Then, on each respective gauge sector, the induced field-strength covariance
coincides with the covariant Feynman expression:
\begin{equation}\label{eq:FFidentity}
\mathbb C(p)D_{\mathrm{red}}\mathbb C(p)^t
=
\mathbb C(p)\left(-\frac{g_\eta}{p^2}\right)\mathbb C(p)^t.
\end{equation}
\end{proposition}
\begin{proof}
Let $p=(-\omega,-k,\kappa,0)^t$ denote the covariant four-momentum and set
$D_{\mathrm{cov}}=-g_\eta/p^2$. For any linear gauge condition $n^tA=0$ with
$n^tp\ne0$, define the projection matrix
\[
R_n=I-\frac{pn^t}{n^tp}.
\]
In the sector $k\ne0$ we choose $n=(0,1,0,0)^t$, whereas for $k=0,\kappa\ne0$
we choose $n=(0,0,1,0)^t$; in either case $n^tp\ne0$. Because the unconstrained
Maxwell kinetic operator is $p^\sharp(p^\sharp)^t-p^2g_\eta^{-1}$, its
restriction to the subspace $\ker n^t$ has the embedded inverse
\begin{equation}\label{eq:gaugeprojection}
D_{\mathrm{red}}=R_nD_{\mathrm{cov}}R_n^t,
\end{equation}
whose nonvanishing $3\times3$ blocks reproduce the inverses of \eqref{eq:Kn}
and \eqref{eq:Kzero}. Since the exterior derivative annihilates pure-gauge
modes, $\mathbb C(p)p=0$, it follows that $\mathbb C(p)R_n=\mathbb C(p)$,
which immediately yields \eqref{eq:FFidentity} as a rational identity away from
the mass-shell poles. Applying the same Feynman $\ii0^+$ prescription to both
sides extends the identity to the corresponding distributional covariances.
\end{proof}

At fixed frequency $\omega$ and nonzero transverse momentum $\kappa\ne0$, the
zero-mode propagator \eqref{eq:Kzeroinv} admits the pointwise limit as
$\eta\downarrow0$:
\begin{equation}\label{eq:zerolimit}
\begin{pmatrix}
-\omega^2/\kappa^4&1/\kappa^2&0\\
1/\kappa^2&0&0\\
0&0&-1/\kappa^2
\end{pmatrix}.
\end{equation}
However, the poles at $\omega=\pm\kappa/\eta$ recede to infinity as
$\eta\downarrow0$, and our Feynman prescription retains their residues when
integrating over $\omega\in\R$. Although the explicit gauge choice in
\eqref{eq:Kzero} assumes $\kappa\ne0$, passing to the gauge-invariant
field-strength representation \eqref{eq:FFidentity} and introducing a positive
proper time $\ell>0$ yields a Gaussian integrand that is completely regular at
$\kappa=0$.

\subsection{Drift--diffusion kernels and the zero-mode limit}
After Wick rotation $t=-\ii\tau$ and $\omega=\ii\nu$, we Fourier transform in
the Euclidean frequency $\nu$ at fixed spatial momenta $(k,\kappa)$. For
proper time $\ell>0$ and Euclidean time separation $\tau$, the resulting
drift--diffusion heat kernel is
\begin{equation}\label{eq:clock}
K_\eta(\ell,\tau;k,\kappa)
=
\frac{\exp[-(\tau-2k\ell)^2/(4\eta^2\ell)-\ell\kappa^2]}
{\sqrt{4\pi\eta^2\ell}}.
\end{equation}
By standard Gaussian convolution, these kernels satisfy the semigroup property
\begin{equation}
\int_\R K_\eta(\ell_2,\tau_2-\tau;k,\kappa)
K_\eta(\ell_1,\tau-\tau_0;k,\kappa)\,\dd\tau
=K_\eta(\ell_1+\ell_2,\tau_2-\tau_0;k,\kappa).
\end{equation}
For $(k,\kappa)\ne(0,0)$, integrating over all proper times
$\ell\in(0,\infty)$ yields the Euclidean Green's function
\begin{equation}\label{eq:Gclock}
G_\eta(\tau;k,\kappa)
=\int_0^\infty K_\eta(\ell,\tau;k,\kappa)\dd\ell
=
\frac{\exp[(k\tau-\sqrt{k^2+\eta^2\kappa^2}|\tau|)/\eta^2]}
{2\sqrt{k^2+\eta^2\kappa^2}},
\end{equation}
which satisfies the differential equation
$(-\eta^2\partial_\tau^2+2k\partial_\tau+\kappa^2)G_\eta=\delta_0(\tau)$, with
its overall normalization fixed by the derivative jump at $\tau=0$.
In the near-null limit $\eta\downarrow0$, $G_\eta(\tau;k,\kappa)$ converges in
the sense of distributions to the Euclidean light-front kernel
\begin{equation}
\frac{\one_{\tau>0}}{2k}e^{-\tau\kappa^2/(2k)}
\end{equation}
for fixed $k>0$, and to the branch supported on $\tau<0$ for fixed $k<0$. At
$k=0$ and fixed $\kappa>0$, the kernel compresses into an instantaneous
contact interaction:
\begin{equation}\label{eq:clockzero}
G_\eta(\tau;0,\kappa)
=\frac{e^{-\kappa|\tau|/\eta}}{2\eta\kappa}
\longrightarrow\frac{\delta_0(\tau)}{\kappa^2}.
\end{equation}
More quantitatively, expanding any test function $\psi\in C_b^2(\R)$ to second
order around $\tau=0$ against this even exponential density yields the error
bound
\begin{equation}
\left|\pair{G_\eta(\cdot;0,\kappa)}{\psi}
-\frac{\psi(0)}{\kappa^2}\right|
\le\frac{\eta^2}{\kappa^4}\norm{\psi''}_\infty.
\end{equation}
Thus, at fixed nonzero spatial momentum, both the light-front modes
($k\ne0$) and the zero-mode contact interaction ($k=0$, $\kappa>0$) arise from
the same finite-tilt kernel. The displayed zero-mode error bound is uniform
when $\kappa$ is bounded away from zero.

For a four-cycle loop with edge proper times $\ell_e$ and longitudinal momenta
$k_e$, integrating over the relative vertex times at fixed overall translation
produces the cyclic constraint factor
\begin{equation}\label{eq:fourclock}
\frac1{\sqrt{4\pi\eta^2T}}
\exp\left[-\frac{(\sum_e\ell_e k_e)^2}{\eta^2T}\right],
\qquad T=\sum_e\ell_e.
\end{equation}
In particular, for the momentum routing $k_e=(k,k-P,k,k-P)$, the exponent
simplifies to $-T(k-vP)^2/\eta^2$, where $v=(\ell_2+\ell_4)/T$. Equivalently,
each proper-time step of length $h$ admits the first-order phase-space
representation
\begin{equation}\label{eq:clockaction}
\int\frac{\dd\nu}{2\pi}
\exp[-h\eta^2\nu^2+\ii\nu(\Delta\tau-2hk)],
\end{equation}
which reproduces $K_\eta(h,\Delta\tau;k,\kappa)$ upon multiplication by
$e^{-h\kappa^2}$. In correlation functions of composite operators, vertex energy
factors act as $\tau$-derivatives prior to setting the intermediate vertex
times equal; maintaining this order of operations automatically preserves all
inverse-propagator contact terms and provides the continuum drift--diffusion
counterpart of discretized light-front worldsheet graphs \cite{Thorn2002}.

\section{Longitudinally weighted four-point integrals}\label{sec:marked}
\subsection{External momenta and loop routing}
We now specialize to collinear spacelike external momenta with covariant
components in the coordinate system of \cref{eq:tiltedcoords} given by
\begin{equation}\label{eq:external}
p_\mu=(0,-P,Q,0),\qquad P>0,\quad Q>0,
\qquad p^2=Q^2.
\end{equation}
We consider the four-point correlator with alternating external insertions
$\mathcal O_+(p),\allowbreak\mathcal O_-(-p),\allowbreak\mathcal O_+(p),\allowbreak\mathcal O_-(-p)$, stripping
off the overall momentum-conserving delta function.

In the alternating chiral cycle, the four internal edge momenta are routed as
$(\ell,\ell-p,\ell,\ell-p)$. In each of the two contact cycles, the internal
momenta are routed as $(\ell,\ell-p,\ell-2p,\ell-p)$, with the reference cut
placed on the first edge $\ell$ immediately following the initial self-dual
insertion. We weight the loop integrand by $\phi(\xi)$, where $\xi=k/P$ is the
dimensionless longitudinal momentum carried by the cut edge $\ell$. Shifting
the cut to another edge simply acts on the resulting longitudinal distribution
by a coordinate translation or reflection.

To cast the loop integrals into dimensionless form, we introduce the parameters
\begin{equation}\label{eq:parameters}
\delta=\frac{\eta^2Q^2}{P^2},\qquad
M=\frac{PL_-}{2\pi}\in\mathbb N,\qquad
T=Q^2\sum_e\ell_e,\qquad
\epsilon=Q^2\ell_{\mathrm{UV}},
\end{equation}
where $\ell_{\mathrm{UV}}$ is the lower cutoff on the sum of the four edge
proper times. On the compactified longitudinal lattice, the quantized loop
momentum takes the values $\xi=j/M$ with $j\in\Z$. Rescaling transverse and
longitudinal momenta by $Q$ and $P$, respectively, sets $p^2=P=1$ in the
dimensionless loop formulas below. In these units, the ultraviolet proper-time
window is $\epsilon\le T\le1$, and the physical spacelike circumference reads
\begin{equation}\label{eq:physicalcirc}
\eta L_-=\frac{2\pi M\sqrt\delta}{Q}.
\end{equation}
Both the source action and the smooth test function $\phi$ are held fixed while
the dimensionless parameters $(\delta,M,\epsilon)$ in \cref{eq:parameters} are
varied.

\subsection{Chiral numerators and Feynman parameters}
For any four-vector $r=(r_0,\bm r)$ in Euclidean signature, we define the
$3\times3$ matrix
\begin{equation}
\mathbb N(r)=(r_0^2-|\bm r|^2)I_3
+2\bm r\bm r^t+2r_0[\bm r]_\times,
\qquad [\bm r]_\times u=\bm r\times u.
\end{equation}
With respect to compatible orthonormal bases of the self-dual and
anti-self-dual two-form spaces, the opposite-chirality block of the
field-strength propagator is proportional to $\mathbb N(r)/(2r^2)$ (up to a
fixed orthogonal basis transformation), whereas the same-chirality block
reduces to the contact identity $I_3/2$. The matrix $\mathbb N(r)$ satisfies
the trace identities
\begin{align}
\tr[\mathbb N(r)\mathbb N(s)^t]
&=4(r\cdot s)^2-r^2s^2,\\
\tr[(\mathbb N(r)\mathbb N(s)^t)^2]
&=16(r\cdot s)^4-16r^2s^2(r\cdot s)^2+3(r^2s^2)^2.
\label{eq:quatidentity}
\end{align}
The first relation follows by direct multiplication, while the second follows
from the property $\mathbb N(r)\mathbb N(r)^t=(r^2)^2I_3$: for any nonzero real
vectors $r,s$, the normalized product $R=\mathbb N(r)\mathbb N(s)^t/(r^2s^2)$
belongs to $SO(3)$ and therefore has eigenvalues $\{1,e^{\ii\theta},e^{-\ii\theta}\}$,
implying the Cayley--Hamilton trace relation $\tr(R^2)=(\tr R)^2-2\tr R$.
Because both sides of \eqref{eq:quatidentity} are polynomial in the components
of $r$ and $s$, the identities extend by analyticity to the complexified shifted
momenta encountered below.

Writing the edge proper times as $\ell_e=T\alpha_e$ on the standard simplex
$\sum_{e=1}^4\alpha_e=1$, we parameterize the alternating cycle by setting
\begin{equation}\label{eq:altpoly}
\begin{gathered}
v=\alpha_2+\alpha_4,\qquad w=v(1-v),\qquad
Z=x^2,\quad Y=x\cdot p,\quad x=\ell-vp,\\
A=Z+2vY+v^2,\qquad
B=Z+2(v-1)Y+(v-1)^2,\\
U=Z+(2v-1)Y-w,\\
\Npol_{\mathrm a}(Z,Y;v)
=16U^4-16ABU^2+3A^2B^2.
\end{gathered}
\end{equation}
Integrating out the remaining two simplex coordinates at fixed $v\in[0,1]$
produces the Jacobian weight $v(1-v)=w$, and completing the square in the
Gaussian exponent yields the Feynman-parameter variance $\mathcal F=w$.

Similarly, for each contact cycle we introduce the linear combinations
\begin{equation}\label{eq:contactdomain}
v=\alpha_2+2\alpha_3+\alpha_4,\quad g=\alpha_3,\qquad
0\le v\le2,\quad \max(0,v-1)\le g\le v/2.
\end{equation}
Integrating over the remaining simplex coordinate at fixed $(v,g)$ yields the
measure weight $\rho(v,g)$ and completed-square variance $\mathcal F(v,g)$:
\begin{equation}\label{eq:contactF}
\rho(v,g)=v-2g,\qquad
\mathcal F(v,g)=v+2g-v^2\ge0.
\end{equation}
Along with $A$ and $B$ from \cref{eq:altpoly}, we define the shifted quadratic
invariants
\begin{equation}
C=Z+2(v-2)Y+(v-2)^2,\qquad
U_{02}=Z+2(v-1)Y+v(v-2),
\end{equation}
in terms of which the contact-cycle numerator polynomial reads
\begin{equation}\label{eq:contactpoly}
\Npol_{\mathrm c}(Z,Y;v)
=B^2\bigl(4U_{02}^2-AC\bigr).
\end{equation}
Here the factor $B^2$ originates from the two inverse-propagator factors
$(\ell-p)^2$ carried by the same-chirality contact edges, whose proper-time
parameters $\alpha_2,\alpha_4$ remain active in the simplex domain
\cref{eq:contactdomain}.

Crucially, both $\Npol_{\mathrm a}$ in \cref{eq:altpoly} and $\Npol_{\mathrm c}$
in \cref{eq:contactpoly} are polynomials of total degree at most four in the
pair of invariants $(Z,Y)$. Because each application of the four-dimensional
momentum-space Laplacian reduces the total degree in $(Z,Y)$ by at least one,
this degree bound controls all inverse powers of $T$ and $\delta$ in our
subsequent error estimates.

\subsection{The Gaussian differential operator}
Acting on polynomials in the invariants $Z=x^2$ and $Y=x\cdot p$ (with
$p^2=1$), the four-dimensional Laplacian $\Box_x$ takes the reduced form
\begin{equation}\label{eq:Lop}
\Lop=4Z\partial_Z^2+8\partial_Z
+4Y\partial_Z\partial_Y+\partial_Y^2.
\end{equation}
For each cycle $\Gamma\in\{\mathrm a,\mathrm c\}$, we define the associated
Gaussian differential symbol
\begin{equation}\label{eq:Pdelta}
\Pcal_{\delta,\Gamma}(T,h;v)
=
\sum_{j=0}^4\frac1{4^j j!T^j}
(\Lop^j\Npol_\Gamma)
\left(\frac{\delta h^2}{4T^2},\frac{h}{2T};v\right),
\end{equation}
where the formal variable $h$ acts as a derivative operator with respect to the
longitudinal test-function argument. Because $\deg_{(Z,Y)}\Npol_\Gamma\le4$,
the polynomial $\Pcal_{\delta,\Gamma}(T,h;v)$ has degree at most eight in $h$.

To incorporate the longitudinal momentum sum or integral, we introduce the
normalized one-dimensional Gaussian kernel and its lattice sampling operator:
\begin{equation}\label{eq:Bkernel}
 g_s(x)=\frac{e^{-x^2/s^2}}{\sqrt\pi s},\qquad
s^2=\frac\delta T,\qquad
\Bcal_{\delta,M}(T,\zeta;\phi)
=\frac1M\sum_{j\in\Z}g_s(j/M-\zeta)\phi(j/M).
\end{equation}
In the longitudinal continuum limit $M=\infty$, the Riemann sum is replaced by
the whole-line convolution integral
\begin{equation}\label{eq:Bcontinuous}
\Bcal_{\delta,\infty}(T,\zeta;\phi)
=\int_\R g_s(\xi-\zeta)\phi(\xi)\,\dd\xi
=e^{\delta\partial_\zeta^2/(4T)}\phi(\zeta).
\end{equation}
For any $\delta>0$ and $T>0$, the series in \eqref{eq:Bkernel} and all of its
$\zeta$-derivatives converge absolutely and locally uniformly in $\zeta$ for
bounded $\phi$, permitting termwise differentiation to arbitrary order.

\begin{definition}[Weighted ultraviolet integrals]\label{def:amplitudes}
For $\phi\in C_b^8(\R)$, the normalized ultraviolet amplitude for the
alternating cycle is defined by
\begin{equation}\label{eq:Ialt}
\Ical_{\delta,M,\mathrm a}^{\epsilon}[\phi]
=\int_\epsilon^1T\,\dd T\int_0^1
w e^{-Tw}\,
\left[
\Pcal_{\delta,\mathrm a}(T,\partial_\zeta;v)
\Bcal_{\delta,M}(T,\zeta;\phi)
\right]_{\zeta=v}\dd v,
\end{equation}
and for each of the two contact cycles by
\begin{equation}\label{eq:Icontact}
\Ical_{\delta,M,\mathrm c}^{\epsilon}[\phi]
=\int_\epsilon^1T\,\dd T\int_0^2\dd v
\int_{\max(0,v-1)}^{v/2}\dd g\,
(v-2g)e^{-T\mathcal F(v,g)}
\left[
\Pcal_{\delta,\mathrm c}(T,\partial_\zeta;v)
\Bcal_{\delta,M}(T,\zeta;\phi)
\right]_{\zeta=v}.
\end{equation}
Here the auxiliary variable $\zeta$ is treated as independent of the Feynman
parameters $(v,g)$; all $\partial_\zeta$-derivatives are evaluated prior to
setting $\zeta=v$. The corresponding null-continuum integrals
$\Ical_{0,\infty,\Gamma}^{\epsilon}[\phi]$ are defined by replacing
$\Pcal_{\delta,\Gamma}$ with $\Pcal_{0,\Gamma}$ and
$\Bcal_{\delta,M}(T,\zeta;\phi)$ with $\phi(\zeta)$.
\end{definition}

Restoring physical dimensions, the ultraviolet contribution of an individual
cycle $\Gamma$ to the connected four-point function is related to the
normalized integral $\Ical_{\delta,M,\Gamma}^{\epsilon}$ by
\begin{equation}\label{eq:physicalprefactor}
\widetilde G_{\Gamma,\mathrm{UV}}
=\frac{Q^4}{576\pi^2d_G}
\Ical_{\delta,M,\Gamma}^{\epsilon}.
\end{equation}
To verify the numerical prefactor in \cref{eq:physicalprefactor}, note that
the sixteen Wick contractions per cycle combined with the four normalization
factors $(6d_G)^{-1/2}$ from \cref{eq:operators} yield $16d_G/(6d_G)^2=4/(9d_G)$.
The four chiral propagator projections contribute $2^{-4}$, the four-dimensional
Gaussian loop integral contributes $(16\pi^2T^2)^{-1}$, and the simplex
change of variables $\ell_e=T\alpha_e$ supplies the Jacobian $T^3\dd T$,
leaving the net measure $T\dd T$ and the overall factor $(576\pi^2d_G)^{-1}$.

\subsection{Derivation for real test functions}\label{sec:realmark}
We now derive \eqref{eq:Pdelta} directly as an exact identity for real Gaussian
densities, thereby justifying its action on general non-analytic test functions
$\phi\in C_b^8(\R)$.

Let $u=\xi-v$ denote the centered longitudinal loop variable. After shifting the
finite-tilt frequency integration contour to its Gaussian saddle point, the
shifted quadratic invariants take the form
\begin{equation}\label{eq:conditional}
Z=x_1^2+x_2^2+\delta\nu^2+u^2/\delta,
\qquad
Y=x_1+\ii\nu+u/\delta,
\end{equation}
where $(x_1,x_2,\nu)$ are independent centered real Gaussian variables with
variances $(2T)^{-1}$, $(2T)^{-1}$, and $(2\delta T)^{-1}$, respectively, while
$u$ is distributed with the one-dimensional Gaussian density
$g_{\sqrt{\delta/T}}(u)$ and weights the test function $\phi(v+u)$ along the
real axis.

To compute the conditional expectation over $(x_1,x_2,\nu)$ at fixed $u$, we
assemble all four variables into the isotropic four-dimensional Gaussian vector
$X=(x_1,x_2,\sqrt\delta\nu,u/\sqrt\delta)\in\R^4$ with expectation
\[
\mathbb E_T[F]=\left(\frac{T}{\pi}\right)^2\int_{\R^4}e^{-T|X|^2}F(X)\,\dd^4X,
\]
and introduce the constant complex four-vectors
\begin{equation}
p_E=(1,0,\ii/\sqrt\delta,1/\sqrt\delta),\qquad
q_E=(0,0,0,\sqrt\delta).
\end{equation}
These vectors satisfy the Euclidean dot-product relations $p_E^2=1$,
$q_E^2=\delta$, and $p_E\cdot q_E=1$, so that $Z=X^2$, $Y=X\cdot p_E$, and
$u=X\cdot q_E$. Introducing a dual generating parameter $h\in\C$ and completing
the square in the Gaussian integral over $X$ yields the exact moment-generating
identity
\begin{equation}\label{eq:Gaussianidentity}
\mathbb E_T\!\left[
\Npol(X^2,X\cdot p_E;v)e^{hu}\right]
=
 e^{\delta h^2/(4T)}\Pcal_\delta(T,h;v).
\end{equation}
Because $\Npol$ is polynomial, applying the heat operator
$e^{\Box_X/(4T)}$ terminates at fourth order and produces \eqref{eq:Pdelta} via
the chain rule on $(Z,Y)$.

Expanding the polynomial symbol as $\Pcal_\delta(T,h;v)=\sum_{r=0}^8c_r(\delta,T,v)h^r$
and inverting the Laplace transform in $h$ via integration by parts shows that
the marginal density of $u=\xi-v$ satisfies the pointwise identity
\begin{equation}\label{eq:conditionalidentity}
g_s(\xi-v)\,
\mathbb E_T[\Npol\mid \xi-v]
=
\sum_{r=0}^8c_r(\delta,T,v)\left.\partial_\zeta^r g_s(\xi-\zeta)\right|_{\zeta=v},
\end{equation}
where the coefficients $c_r(\delta,T,v)$ are independent of $\xi$.
Multiplying \cref{eq:conditionalidentity} by any smooth test function
$\phi(\xi)\in C_b^8(\R)$ and either integrating over $\xi\in\R$ or summing over
the lattice points $\xi=j/M$ immediately yields the representations
\cref{eq:Ialt,eq:Icontact}. Notably, while the analytic continuation acts on
the polynomial numerator and the frequency contour, the longitudinal test
function $\phi$ is evaluated exclusively along the real axis.

\section{Uniform convergence and the ultraviolet finite part}\label{sec:joint}
\subsection{Polynomial numerators and the uniform estimate}
Both the alternating cycle and the two contact cycles can be treated within a
single unified framework. Let $\Omega$ be a compact parameter domain of finite
Lebesgue measure, let $\rho\in L^1(\Omega)$ be a real weight, and let
$v:\Omega\to\R$ be a bounded measurable function. Suppose further that the
measurable variance function satisfies $0\le\mathcal F(\omega)\le F_*$ on $\Omega$, and
consider a family of numerator polynomials of total degree at most four,
\begin{equation}\label{eq:polyclass}
\Npol_\omega(Z,Y)=\sum_{m+\ell\le4}
 c_{m\ell}(\omega)Z^mY^\ell,
\qquad c_{m\ell}\in L^\infty(\Omega).
\end{equation}
For each integer $k\ge0$, we equip the space of bounded $C^k$ test functions
with the norm
\[
\|\phi\|_{C_b^k}=\max_{0\le r\le k}\|\phi^{(r)}\|_\infty,
\qquad
C_b^k(\R)=\{\phi\in C^k(\R):\|\phi\|_{C_b^k}<\infty\}.
\]
Associating the differential symbol $\Pcal_{\delta,\omega}$ to $\Npol_\omega$
via \eqref{eq:Pdelta}, we consider the general weighted ultraviolet integral
\begin{equation}\label{eq:generalI}
\Ical_{\delta,M}^{\epsilon}[\phi]
=\int_\epsilon^1T\,\dd T\int_\Omega
\rho(\omega)e^{-T\mathcal F(\omega)}
\left[\Pcal_{\delta,\omega}(T,\partial_\zeta)
\Bcal_{\delta,M}(T,\zeta;\phi)\right]_{\zeta=v(\omega)}\dd\omega,
\end{equation}
along with its null-continuum counterpart $\Ical_{0,\infty}^{\epsilon}[\phi]$,
obtained by replacing $\Pcal_{\delta,\omega}$ with $\Pcal_{0,\omega}$ and
$\Bcal_{\delta,M}(T,\zeta;\phi)$ with $\phi(\zeta)$. The alternating cycle corresponds to
$\Omega=[0,1]$ with $\rho(v)=\mathcal F(v)=v(1-v)$, while the contact cycles
correspond to the two-dimensional domain and weights specified in
\eqref{eq:contactdomain}--\eqref{eq:contactF}.

Because every term in the reduced Laplacian \cref{eq:Lop} lowers the total
polynomial degree in $(Z,Y)$ by at least one, each monomial generated in the
expansion of $\Lop^j\Npol_\omega(Z,Y)$ has the form
$c_{jm\ell}(\omega)Z^mY^\ell$ with exponents obeying the fundamental degree
constraint
\begin{equation}\label{eq:degreebound}
j+m+\ell\le4.
\end{equation}
Substituting $Z=\delta h^2/(4T^2)$ and $Y=h/(2T)$ into \eqref{eq:Pdelta}, we
see that each such monomial contributes to $\Pcal_{\delta,\omega}(T,\partial_v)$
a constant numerical multiple $4^{-j-m}2^{-\ell}/j!$ of the differential
monomial
\begin{equation}\label{eq:genericterm}
 c_{jm\ell}(\omega)
 \delta^mT^{-j-2m-\ell}\partial_v^{2m+\ell}.
\end{equation}
Collecting the $L^1(\Omega)$ norms of all resulting coefficients into the finite
norm
\begin{equation}\label{eq:coefficientnorm}
\mathcal C_{\Npol,\rho}
=\sum_{j,m,\ell}\frac{1}{4^{j+m}2^\ell j!}
 \int_\Omega |\rho(\omega)c_{jm\ell}(\omega)|\,\dd\omega,
\end{equation}
the constants in the two error estimates proving \cref{thm:joint} are bounded
by universal numerical multiples of $\mathcal C_{\Npol,\rho}$.

\begin{theorem}[Joint near-null, lattice, and ultraviolet estimate]\label{thm:joint}
For any integral of the form \eqref{eq:generalI}, there exists a universal
numerical constant $C_0>0$ such that, with $C=C_0\mathcal C_{\Npol,\rho}$, one
has for all $\phi\in C_b^8(\R)$, $M\in\mathbb N$, and $0<\delta\le\epsilon<1$
the uniform bound
\begin{equation}\label{eq:jointbound}
\left|\Ical_{\delta,M}^{\epsilon}[\phi]
-\Ical_{0,\infty}^{\epsilon}[\phi]\right|
\le C\norm{\phi}_{C_b^8}
\left(\frac\delta{\epsilon^3}
+\frac1{M^2\delta^3\epsilon}\right).
\end{equation}
Here $C$ is completely independent of $\delta,\epsilon$, and $M$. In
particular, \cref{eq:jointbound} holds for the alternating amplitude
\cref{eq:Ialt}, for each contact amplitude \cref{eq:Icontact}, and for their
total sum.
\end{theorem}

\subsection{The continuum tilt error}
We first bound the continuum tilt discrepancy
$\Ical_{\delta,\infty}^{\epsilon}[\phi]-\Ical_{0,\infty}^{\epsilon}[\phi]$. Let
$H_a=e^{a\partial_v^2}$ denote the one-dimensional heat semigroup for $a>0$,
which obeys the standard $L^\infty$ bounds
\begin{equation}\label{eq:heatbound}
\|H_a\psi\|_\infty\le\|\psi\|_\infty,
\qquad
\|(H_a-1)\psi\|_\infty\le a\|\psi''\|_\infty
\end{equation}
for every $\psi\in C_b^2(\R)$, where the second inequality follows by
integrating $\partial_s H_s\psi=H_s\psi''$ over $s\in[0,a]$.

Consider a generic monomial term \cref{eq:genericterm}. When $m\ge1$, the
corresponding term is absent in the null operator $\Pcal_{0,\omega}$. Since
$\delta\le\epsilon\le T\le1$ and $j+m+\ell\le4$, we can factor out one power of
$\delta/T\le1$ to obtain
\begin{equation}\label{eq:tiltmonomial}
\delta^mT^{-j-2m-\ell}
\le\delta T^{-j-m-\ell-1}
\le\delta T^{-5}.
\end{equation}
Because the derivative order satisfies $2m+\ell\le8$, the first bound in
\cref{eq:heatbound} controls the action of this term on $H_{\delta/(4T)}\phi$
by $\norm{\phi}_{C_b^8}$.

When $m=0$, the differential prefactor $c_{j0\ell}(\omega)T^{-j-\ell}\partial_v^\ell$
is identical in $\Pcal_{\delta,\omega}$ and $\Pcal_{0,\omega}$, so the
discrepancy arises solely from the heat-smoothing difference
$(H_{\delta/(4T)}-1)\phi^{(\ell)}$. Applying the second estimate in
\cref{eq:heatbound} and using $j+\ell\le4$, we bound this contribution by
\begin{equation}
T^{-j-\ell}\frac\delta{4T}
\|\phi^{(\ell+2)}\|_\infty
\le C\delta T^{-5}\norm{\phi}_{C_b^8},
\end{equation}
which in fact requires only six derivatives of $\phi$ since $\ell\le4$.
Multiplying by the proper-time measure $T\dd T$, using $e^{-T\mathcal F}\le1$,
and integrating over $\Omega$ and $T\in[\epsilon,1]$, we arrive at the
continuum tilt estimate
\begin{equation}\label{eq:continuumerror}
\left|\Ical_{\delta,\infty}^{\epsilon}[\phi]
-\Ical_{0,\infty}^{\epsilon}[\phi]\right|
\le C\norm{\phi}_{C_b^8}
\delta\int_\epsilon^1T^{-4}\dd T
\le C\norm{\phi}_{C_b^8}\frac\delta{\epsilon^3}.
\end{equation}

\subsection{The longitudinal lattice error}
To bound the discretization error
$\Ical_{\delta,M}^{\epsilon}[\phi]-\Ical_{\delta,\infty}^{\epsilon}[\phi]$, we
employ a whole-line trapezoidal quadrature bound under explicit $W^{2,1}(\R)$
regularity.

\begin{lemma}[Whole-line sampling]\label{lem:trapezoid}
For every $f\in W^{2,1}(\R)$ and lattice spacing $h>0$, the series
$\sum_{j\in\Z}f(jh)$ converges absolutely and satisfies
\begin{equation}\label{eq:trapezoid}
\left|h\sum_{j\in\Z}f(jh)-\int_\R f(x)\dd x\right|
\le\frac{h^2}{8}\|f''\|_{L^1}.
\end{equation}
\end{lemma}
\begin{proof}
Identify $f$ with its continuously differentiable representative. On each lattice
cell $I_j=[jh,(j+1)h]$, the fundamental theorem of calculus yields
\[
h|f(jh)|\le\int_{I_j}|f(x)|\,\dd x
+h\int_{I_j}|f'(x)|\,\dd x,
\]
and summing over $j\in\Z$ establishes the absolute convergence of the series.
Let $L_jf$ denote the affine interpolant of $f$ matching its values at the
endpoints of $I_j$. Integrating by parts twice against the Peano kernel on
$I_j$ gives the exact local quadrature identity
\[
\int_{I_j}(L_jf-f)\,\dd x
=\frac12\int_{I_j}(x-jh)((j+1)h-x)f''(x)\,\dd x.
\]
Bounding the quadratic kernel by $h^2/8$, summing over $j\in\Z$, and noting that
$f(x)\to0$ as $|x|\to\infty$ proves \eqref{eq:trapezoid}. By absolute
continuity of $f$ and $f'$, the identity holds across $W^{2,1}(\R)$.
\end{proof}

Fix a monomial term \cref{eq:genericterm} of derivative order $r=2m+\ell$, and
consider the sampled integrand as a function of $x\in\R$:
\begin{equation}
f_{r,s,v}(x)=\partial_v^rg_s(x-v)\phi(x).
\end{equation}
By scale invariance of the Gaussian kernel, the $L^1$ norms of its derivatives
scale as $\|g_s^{(a)}\|_1=C_as^{-a}$. Because $s^2=\delta/T\le1$, expanding
$f_{r,s,v}''(x)$ via the Leibniz rule yields the uniform $L^1$ bound
\begin{equation}\label{eq:L1bound}
\|f_{r,s,v}''\|_1
\le C_r\norm{\phi}_{C_b^2}s^{-r-2},
\end{equation}
independently of the center point $v$. Applying \cref{lem:trapezoid} with step
size $h=M^{-1}$ and multiplying by the prefactor $\delta^mT^{-j-2m-\ell}$ from
\cref{eq:genericterm}, we find that each monomial contributes to the lattice
discrepancy at most
\begin{align}\label{eq:latticepower}
\frac{C}{M^2}\delta^mT^{-j-2m-\ell}s^{-(2m+\ell+2)}
&=\frac{C}{M^2}\delta^{-1-\ell/2}T^{1-j-m-\ell/2}\nonumber\\
&\le\frac{C}{M^2}\delta^{-3}T^{-3},
\end{align}
where the second line uses $\ell\le4$, $\delta\le1$, and the inequality
$4-j-m-\ell/2\ge0$ implied by \cref{eq:degreebound}. Multiplying by the
proper-time measure $T\dd T$ and integrating over $T\in[\epsilon,1]$ yields the
discretization bound
\begin{equation}\label{eq:latticeerror}
\left|\Ical_{\delta,M}^{\epsilon}[\phi]
-\Ical_{\delta,\infty}^{\epsilon}[\phi]\right|
\le\frac{C\norm{\phi}_{C_b^2}}{M^2\delta^3}
\int_\epsilon^1T^{-2}\dd T
\le\frac{C\norm{\phi}_{C_b^2}}{M^2\delta^3\epsilon}.
\end{equation}
Combining \cref{eq:continuumerror} and \cref{eq:latticeerror} via the triangle
inequality completes the proof of \cref{thm:joint}.

\subsection{Joint scaling and decompactification}
\begin{corollary}\label{cor:scaling}
If the parameters $(\delta,M,\epsilon)$ approach the joint limit along any
trajectory satisfying
\begin{equation}\label{eq:scalings}
\frac{\delta}{\epsilon^3}\longrightarrow0,
\qquad
M^2\delta^3\epsilon\longrightarrow\infty,
\end{equation}
then the total discrepancy in \cref{eq:jointbound} vanishes for every
$\phi\in C_b^8(\R)$. In particular, along power-law trajectories
$\delta=\epsilon^a$ and $M\ge\epsilon^{-b}$ with $a>3$ and $2b>3a+1$, the error
decays as $O(\epsilon^{a-3}+\epsilon^{2b-3a-1})$.
\end{corollary}
For instance, the benchmark choice $a=4$ and $b=7$ guarantees an $O(\epsilon)$
convergence rate while sending the physical circumference $\eta L_-\to\infty$.
More generally, the joint scaling conditions \cref{eq:scalings} automatically
enforce $M^2\delta\to\infty$ via the identity
$M^2\delta=(M^2\delta^3\epsilon)/(\delta^2\epsilon)$. In view of
\cref{eq:physicalcirc}, any trajectory satisfying \eqref{eq:scalings}
necessarily decompactifies the spacelike longitudinal circle in physical units.

To illustrate the role of lattice effects, note that for
constant $\phi=1$ the sampling kernel admits the exact Poisson summation
representation
\begin{equation}\label{eq:poisson}
\frac1M\sum_{j\in\Z}g_{\sqrt{\delta/T}}(j/M-v)
=\sum_{r\in\Z}
 e^{-\pi^2M^2\delta r^2/T}e^{2\pi\ii rMv}.
\end{equation}
If $M$ were held fixed while taking $\delta\downarrow0$, the non-zero winding
modes ($r\neq0$) in \eqref{eq:poisson} would fail to decay. The second error
term in \eqref{eq:jointbound} bounds these oscillatory wrapping contributions
even after up to eight longitudinal derivatives have been applied.

\subsection{The ultraviolet finite part in the fixed window}
To isolate the ultraviolet divergences as $\epsilon\downarrow0$, we expand the
null differential symbol $\Pcal_{0,\Gamma}(T,h;v)$ in inverse powers of proper
time:
\begin{equation}\label{eq:pkdef}
\Pcal_{0,\Gamma}(T,h;v)=\sum_{k=0}^4T^{-k}p_{k,\Gamma}(v,h),
\qquad \deg_h p_{k,\Gamma}\le k,
\end{equation}
where for a general parameter space $\Omega$ the polynomials $p_{k,\Gamma}$ may
also depend on the remaining Feynman parameters, while the differential
argument $h=\partial_\zeta$ acts solely on the test function $\phi$. We define
the quadratic and linear power-divergence functionals by
\begin{align}
A_\Gamma[\phi]
&=\int_\Omega\rho\,
\bigl[p_{4,\Gamma}(\partial_\zeta)\phi(\zeta)\bigr]_{\zeta=v}\dd\omega,\nonumber\\
B_\Gamma[\phi]
&=\int_\Omega\rho\,
\bigl[(p_{3,\Gamma}-\mathcal Fp_{4,\Gamma})(\partial_\zeta)
\phi(\zeta)\bigr]_{\zeta=v}\dd\omega,\label{eq:powerfunctionals}
\end{align}
and the logarithmic divergence functional by
\begin{equation}\label{eq:resfunctional}
\mathfrak R_\Gamma[\phi]
=\int_\Omega\rho\left[
 p_{2,\Gamma}-\mathcal Fp_{3,\Gamma}
 +\tfrac12\mathcal F^2p_{4,\Gamma}
\right](\partial_\zeta)\phi(\zeta)\big|_{\zeta=v}\,\dd\omega.
\end{equation}
Because $\mathcal F$ and all polynomial coefficients are bounded on $\Omega$,
subtracting the three singular Laurent terms in $T$ leaves a proper-time
integrand that is uniformly bounded as $T\downarrow0$. Integrating over
$T\in[\epsilon,1]$ therefore yields the small-$\epsilon$ asymptotic expansion
\begin{equation}\label{eq:nullasymptotic}
\Ical_{0,\infty,\Gamma}^{\epsilon}[\phi]
=\frac{A_\Gamma[\phi]}{2\epsilon^2}
+\frac{B_\Gamma[\phi]}{\epsilon}
+\mathfrak R_\Gamma[\phi]\log(1/\epsilon)
+\mathcal F_{\mathrm{UV},\Gamma}[\phi]
+O(\epsilon\norm{\phi}_{C_b^4}).
\end{equation}
Specifically, letting
\[
\mathcal J_\Gamma(T;\phi)
=T\int_\Omega\rho e^{-T\mathcal F}
\bigl[\Pcal_{0,\Gamma}(T,\partial_\zeta)\phi(\zeta)\bigr]_{\zeta=v}\dd\omega,
\]
the renormalized ultraviolet finite part on the interval $T\in(0,1]$ takes the
explicit form
\begin{equation}\label{eq:finiteUV}
\begin{split}
\mathcal F_{\mathrm{UV},\Gamma}[\phi]
={}&-\tfrac12A_\Gamma[\phi]-B_\Gamma[\phi]\\
&+\int_0^1\left[
\mathcal J_\Gamma(T;\phi)
-\frac{A_\Gamma[\phi]}{T^3}
-\frac{B_\Gamma[\phi]}{T^2}
-\frac{\mathfrak R_\Gamma[\phi]}T
\right]\dd T.
\end{split}
\end{equation}
The bracketed integrand in \eqref{eq:finiteUV} is $O(1)$ as $T\downarrow0$,
ensuring both the absolute convergence of $\mathcal F_{\mathrm{UV},\Gamma}[\phi]$
and the $O(\epsilon\norm{\phi}_{C_b^4})$ remainder bound in
\eqref{eq:nullasymptotic}. Evaluating these coefficients for the unweighted
alternating cycle ($\phi=1$) gives
\begin{equation}\label{eq:unmarkedpower}
\Ical_{0,\infty,\mathrm a}^{\epsilon}[1]
=\frac{30}{\epsilon^2}-\frac{48}{\epsilon}
+14\log(1/\epsilon)+\mathcal F_{\mathrm{UV},\mathrm a}[1]+O(\epsilon).
\end{equation}

Introducing the dimensionless renormalization scale $\widehat\mu^2=\mu^2/Q^2$,
we define the universal counterterm functional
\begin{equation}\label{eq:commoncounterterm}
\mathcal S_\Gamma^{\epsilon,\mu}[\phi]
=\frac{A_\Gamma[\phi]}{2\epsilon^2}
+\frac{B_\Gamma[\phi]}{\epsilon}
+\mathfrak R_\Gamma[\phi]
\log\frac1{\epsilon\widehat\mu^2}.
\end{equation}

\begin{corollary}[Agreement after a common subtraction]\label{cor:finite}
Along any scaling trajectory satisfying \cref{eq:scalings}, subtracting the
common counterterm \cref{eq:commoncounterterm} from the finite-tilt lattice
integral yields the exact null-continuum renormalized limit:
\begin{equation}
\lim_{\epsilon\downarrow0}
\left(\Ical_{\delta,M,\Gamma}^{\epsilon}
-\mathcal S_\Gamma^{\epsilon,\mu}\right)[\phi]
=
\mathcal F_{\mathrm{UV},\Gamma}[\phi]
+\mathfrak R_\Gamma[\phi]\log\widehat\mu^2,
\end{equation}
with uniform convergence on bounded subsets of $C_b^8(\R)$.
\end{corollary}
\begin{proof}
Subtract \cref{eq:commoncounterterm} from both terms on the left-hand side of
\cref{eq:jointbound} and combine \cref{thm:joint} with the asymptotic expansion
\cref{eq:nullasymptotic}.
\end{proof}

Equation~\eqref{eq:commoncounterterm} uniquely specifies the minimal
subtraction scheme as a functional of the longitudinal weight $\phi$ on the
fixed proper-time window $T\in(0,1]$. Any additional finite renormalization
applied identically to both representations shifts their limits by the same
amount. Whereas finite renormalizations of the unweighted generating functional
correspond to local source counterterms \cite{Osborn2003,Vassilevich2003},
modifying the subtraction for weighted integrals requires specifying how the
counterterm acts on $\phi$.

\section{Longitudinal contact distributions}\label{sec:residues}
\subsection{The three logarithmic coefficients}
Although the logarithmic divergence functional \eqref{eq:resfunctional}
formally involves test-function derivatives up to fourth order, for the
covariant Maxwell numerators we can integrate by parts to transfer all
derivatives onto the Feynman-parameter coefficient polynomials. A careful
evaluation of the resulting endpoint jets reveals that all higher-derivative
boundary terms cancel, leaving pure order-zero measures.

\begin{theorem}[Longitudinal logarithmic coefficients]\label{thm:residue}
Under the normalization and loop-momentum routings specified in
\cref{sec:marked}, the logarithmic divergence functionals of the alternating
and contact cycles are given by
\begin{align}
\mathfrak R_{\mathrm a}[\phi]
&=8\int_0^1\phi(v)\dd v+3\phi(0)+3\phi(1),\label{eq:altres}\\
\mathfrak R_{\mathrm c,1}[\phi]
=\mathfrak R_{\mathrm c,2}[\phi]
&=8\int_0^2\phi(v)\dd v.\label{eq:ctres}
\end{align}
These identities hold for every test function $\phi$ that is of class $C^4$ on
an open neighborhood of the respective closed intervals $[0,1]$ and $[0,2]$.
\end{theorem}

\subsection{Endpoint terms in the alternating cycle}
Evaluating \cref{eq:Lop,eq:Pdelta} on the alternating-cycle numerator
\cref{eq:altpoly} and substituting the result into \cref{eq:resfunctional}, we
obtain the fourth-order representation
\begin{equation}\label{eq:a-functional}
\mathfrak R_{\mathrm a}[\phi]
=\int_0^1\sum_{r=0}^4a_r(v)\phi^{(r)}(v)\dd v,
\qquad w=v(1-v),
\end{equation}
where the coefficient polynomials $a_r(v)$ read explicitly
\begin{align}
a_0&=6w(1+20w+210w^2),\nonumber\\
a_1&=30w^2(2v-1)(1+21w),\nonumber\\
a_2&=w^2(4+141w-378w^2),\label{eq:acoefs}\\
a_3&=7w^3(2v-1)(2-3w),\nonumber\\
a_4&=\tfrac12w^3(1-w)(1-3w).\nonumber
\end{align}
We emphasize that all five polynomials in \eqref{eq:acoefs} arise solely from
the smooth bulk numerator \cref{eq:altpoly} without any a priori endpoint
insertions. In the interior of $(0,1)$, their formal Lagrange adjoint collapses
to a constant:
\begin{equation}\label{eq:interior}
\sum_{r=0}^4(-\partial_v)^ra_r(v)=8.
\end{equation}
Integrating \eqref{eq:a-functional} by parts repeatedly over $[0,1]$ generates
the boundary sum
\begin{equation}\label{eq:boundaryformula}
\sum_{r=1}^4\sum_{k=0}^{r-1}
(-1)^k\left[a_r^{(k)}(v)
\phi^{(r-1-k)}(v)\right]_0^1.
\end{equation}
Because $w=v(1-v)$ vanishes to first order at both endpoints, the polynomials
$a_1,a_2,a_3$ vanish at $v\in\{0,1\}$ to orders at least $2,2,3$, respectively,
and therefore contribute no boundary terms at all to \eqref{eq:boundaryformula}.
For the fourth-order coefficient $a_4$, the endpoint expansions
\begin{equation}
a_4(v)=\tfrac12v^3+O(v^4),\qquad
a_4(v)=\tfrac12(1-v)^3+O((1-v)^4)
\end{equation}
show that $a_4,a_4'$, and $a_4''$ vanish at both $v=0$ and $v=1$, eliminating
all boundary terms involving $\phi',\phi''$, and $\phi'''$. Only the $k=3$
term survives, with $a_4'''(0)=3$ and $a_4'''(1)=-3$. Combining
\eqref{eq:interior} with \eqref{eq:boundaryformula} establishes \cref{eq:altres}.
Thus, the logarithmic divergence of the alternating cycle defines a positive
Radon measure with endpoint Dirac masses, even though its Gaussian derivation
proceeds through fourth-order derivatives of $\phi$.

\subsection{Boundary cancellation in the contact cycles}
For each contact cycle, we first extract the coefficients of $h^r$ in the
logarithmic combination prior to integrating over the auxiliary simplex
parameter $g$:
\begin{equation}\label{eq:ctR}
R_r(v,g)=[h^r]\left(
 p_{2,\mathrm c}(v,h)
 -\mathcal F(v,g)p_{3,\mathrm c}(v,h)
 +\tfrac12\mathcal F(v,g)^2p_{4,\mathrm c}(v,h)\right).
\end{equation}
Because the integration limits for $g$ in \cref{eq:contactdomain} change
piecewise at $v=1$, integrating over $g$ defines two sets of polynomial
coefficients on the subintervals $[0,1]$ and $[1,2]$:
\begin{align}
b_r^<(v)&=\int_0^{v/2}(v-2g)R_r(v,g)\dd g,
&&0\le v\le1,\label{eq:bdef}\\
b_r^>(v)&=\int_{v-1}^{v/2}(v-2g)R_r(v,g)\dd g,
&&1\le v\le2.\nonumber
\end{align}
The explicit polynomials $b_r^\lessgtr(v)$ are recorded in \cref{app:contact}.
On both subintervals, their formal adjoints reduce to the same constant:
\begin{equation}
\sum_{r=0}^4(-\partial_v)^r b_r^<(v)
=\sum_{r=0}^4(-\partial_v)^r b_r^>(v)=8.
\end{equation}
At the exterior boundaries $v=0$ and $v=2$, all boundary jets in
\eqref{eq:boundaryformula} vanish identically. At the internal interface $v=1$,
integrating by parts on $[0,1]$ yields the nonvanishing boundary term
$+\frac14\phi'(1)$, whereas integrating by parts on $[1,2]$ yields the opposite
boundary term $-\frac14\phi'(1)$, with all other derivative orders vanishing at
$v=1$. Adding the two subintervals cancels the $\phi'(1)$ interface contribution
exactly and establishes \cref{eq:ctres}. In particular, the piecewise kink in
the simplex domain at $v=1$ leaves neither a Dirac mass nor a dipole
distribution in the final logarithmic coefficient.

\begin{table}[t]
\centering
\begin{tabular}{c c c c}
\toprule
Weight & Alternating cycle & Each contact cycle & Sum of three\\
\midrule
$1$ & $14$ & $16$ & $46$\\
$\xi$ & $7$ & $16$ & $39$\\
$\xi^2$ & $17/3$ & $64/3$ & $145/3$\\
\bottomrule
\end{tabular}
\caption{Moments of the normalized longitudinal logarithmic residues.
Polynomial weights can be evaluated either directly from the finite Gaussian
formulas or by choosing compactly supported smooth test functions that coincide
with $\xi^m$ on an open neighborhood of the support of the residue measure.}\label{tab:moments}
\end{table}

\subsection{Physical normalization and momentum routing}
Multiplying the normalized residue \cref{eq:altres} by the physical prefactor
\cref{eq:physicalprefactor} and by the factor of $2$ from
$\mu\partial_\mu\log\mu^2$, we find that the renormalization-scale derivative
of the alternating cycle under the subtraction \cref{eq:commoncounterterm} is
\begin{equation}\label{eq:physicalresidue}
\frac{Q^4}{288\pi^2d_G}
\left(8\int_0^1\phi(v)\dd v+3\phi(0)+3\phi(1)\right).
\end{equation}
Summing over all three cycles for the unweighted correlator ($\phi=1$) yields
the total logarithmic scale coefficient $23Q^4/(144\pi^2d_G)$, in agreement
with Table~\ref{tab:moments}.

We note that the support and endpoint locations in \cref{eq:altres,eq:ctres}
are tied to our choice of momentum-routing cut. If the new longitudinal loop
variable is $\xi'=\xi-a$, the pushed-forward residue satisfies
$\mathfrak R'[\phi]=\mathfrak R[\phi(\,\cdot-a)]$, and its support, including
any endpoint Dirac masses, translates by $-a$. In the original routing, choosing
a test function $\phi$ that vanishes near $0$ and $1$ filters out the alternating-cycle endpoint
masses altogether. Thus, both
the momentum-routing convention and the behavior of the weight at the endpoints
form an integral part of the definition of the weighted observable.

Finally, our analysis highlights a sharp conceptual distinction between two
types of contact contributions. First, \cref{eq:selfcontactfull} represents a
\emph{spacetime} contact distribution arising when two composite insertions are
joined by a same-chirality propagator edge; this mechanism generates the two
contact cycles. Second, the Dirac masses $3\delta_0+3\delta_1$ in
\cref{eq:altres} are \emph{longitudinal momentum-fraction} endpoint
distributions that emerge in the alternating cycle after integrating out the
transverse and frequency loop momenta and extracting the ultraviolet logarithm.
Distinguishing these two mechanisms avoids any ambiguity or double counting
when comparing covariant and light-front loop expansions.

\section{Path dependence of the joint limit}\label{sec:subtraction}
\subsection{An exact quadratic-moment difference}
To test the sharpness of the $\delta\epsilon^{-3}$ continuum tilt bound in
\cref{thm:joint}, we first evaluate the alternating cycle exactly on the
quadratic weight $\phi(\xi)=\xi^2$, for which the heat convolution reads
\begin{equation}
\Bcal_{\delta,\infty}(T,v;\xi^2)=v^2+\frac\delta{2T}.
\end{equation}
Because $\partial_v^r(v^2+\delta/(2T))$ vanishes for $r\ge3$, only the terms of
degree $r\in\{0,1,2\}$ in \cref{eq:Pdelta} contribute. Substituting these
terms gives a continuum tilt discrepancy that is strictly linear in $\delta$:
\begin{equation}\label{eq:quadraticexact}
\Ical_{\delta,\infty,\mathrm a}^{\epsilon}[\xi^2]
-\Ical_{0,\infty,\mathrm a}^{\epsilon}[\xi^2]
=\delta\int_\epsilon^1\dd T\int_0^1\dd v\,
T w e^{-Tw}\,\mathscr D_2(T,w),
\end{equation}
where the rational kernel $\mathscr D_2(T,w)$ takes the explicit form
\begin{equation}\label{eq:D2}
\begin{split}
\mathscr D_2(T,w)=\frac1{2T^5}\bigl[
&3T^4w^4-T^3(72w^3+16w^2)\\
&+T^2(540w^2+160w+16)\\
&-T(1440w+320)+1080\bigr].
\end{split}
\end{equation}
Expanding the exponential $e^{-Tw}$ in powers of $Tw$ and integrating termwise
over $v\in[0,1]$ yields the small-$T$ Laurent expansion of the proper-time
integrand:
\[
\int_0^1Tw e^{-Tw}\mathscr D_2(T,w)\,\dd v
=\frac{90}{T^4}-\frac{206}{3T^3}
+\frac{55}{3T^2}-\frac{8}{3T}+O(1).
\]
Integrating over $T\in[\epsilon,1]$ then produces the exact small-$\epsilon$
asymptotics
\begin{equation}\label{eq:D2asymptotic}
\begin{split}
\Ical_{\delta,\infty,\mathrm a}^{\epsilon}[\xi^2]
-\Ical_{0,\infty,\mathrm a}^{\epsilon}[\xi^2]
=\delta\biggl[
&\frac{30}{\epsilon^3}
-\frac{103}{3\epsilon^2}
+\frac{55}{3\epsilon}\\
&-\frac83\log(1/\epsilon)+O(1)\biggr],
\end{split}
\end{equation}
where the $O(1)$ remainder is independent of $\delta$.

\subsection{Compactly supported test functions}
Although the polynomial $\xi^2$ is unbounded and thus lies outside $C_b^8(\R)$,
the rapid decay of the Gaussian kernel $g_s(\xi-v)$ allows us to localize
\eqref{eq:D2asymptotic} to compactly supported smooth test functions with an
exponentially small error.

\begin{lemma}[Localization of polynomial test functions]\label{lem:localization}
Fix $a>0$ and let $\phi\in C_c^\infty(\R)$ be any smooth compactly supported
test function that coincides with $\xi^2$ on the expanded interval $[-a,1+a]$.
Then there exists a constant $C_{a,\phi}>0$ such that, for all
$0<\delta\le\epsilon<1$,
\begin{equation}\label{eq:localization}
\left|\Ical_{\delta,\infty,\mathrm a}^{\epsilon}[\phi-
\xi^2]\right|
\le C_{a,\phi}\,\delta^{-2}\epsilon^{-2}
\exp\left(-\frac{a^2\epsilon}{4\delta}\right),
\end{equation}
while for the null-continuum integral one has identically
$\Ical_{0,\infty,\mathrm a}^{\epsilon}[\phi-\xi^2]=0$.
\end{lemma}
\begin{proof}
Consider a generic differential monomial \cref{eq:genericterm} of derivative
order $r=2m+\ell$ and set $s^2=\delta/T$. For every $v\in[0,1]$, the difference
$\phi(\xi)-\xi^2$ vanishes identically whenever $|\xi-v|<a$ and satisfies the
quadratic growth bound $|\phi(\xi)-\xi^2|\le C(1+|\xi|^2)$ on the exterior
region $|\xi-v|\ge a$. Rescaling the integration variable by $s$ and absorbing
the Hermite polynomial and quadratic growth factors into half of the Gaussian
exponent yields the tail bound
\begin{equation}
\int_{|\xi-v|\ge a}
|\partial_v^rg_s(\xi-v)|\,
|\phi(\xi)-\xi^2|\,\dd\xi
\le C_{a,r,\phi}s^{-r}e^{-a^2/(4s^2)}.
\end{equation}
Multiplying by the coefficient $\delta^mT^{-j-2m-\ell}$ from
\cref{eq:genericterm} and using $s^2=\delta/T$, $\ell\le4$, and $j+m+\ell\le4$,
we bound each monomial contribution at fixed $T$ by
\begin{equation}
C\delta^{-\ell/2}T^{-j-m-\ell/2}e^{-a^2T/(4\delta)}
\le C\delta^{-2}T^{-4}e^{-a^2T/(4\delta)}.
\end{equation}
Multiplying by $T\dd T$, bounding $e^{-a^2T/(4\delta)}\le e^{-a^2\epsilon/(4\delta)}$
for $T\ge\epsilon$, and integrating over $T\in[\epsilon,1]$ establishes
\cref{eq:localization}. Finally, because $\Ical_{0,\infty,\mathrm a}^{\epsilon}$
depends only on the fourth-order jet of the test function on $[0,1]$, where
$\phi(\xi)=\xi^2$, the null-continuum difference vanishes identically.
\end{proof}

\begin{proposition}[A nonzero joint-limit discrepancy]\label{prop:counterexample}
Fix $c>0$ and let $\phi\in C_c^\infty(\R)$ be chosen as in
\cref{lem:localization}. Along any joint scaling trajectory with
$\delta=c\epsilon^3$ and $M^2\delta^3\epsilon\to\infty$ (for instance,
$M\ge\epsilon^{-6}$), one has
\begin{equation}\label{eq:30c}
\lim_{\epsilon\downarrow0}
\left(
\Ical_{\delta,M,\mathrm a}^{\epsilon}[\phi]
-\Ical_{0,\infty,\mathrm a}^{\epsilon}[\phi]
\right)=30c.
\end{equation}
\end{proposition}
\begin{proof}
Because $\phi\in C_c^\infty(\R)\subset C_b^8(\R)$, the lattice discretization
error $\Ical_{\delta,M,\mathrm a}^{\epsilon}[\phi]-\Ical_{\delta,\infty,\mathrm a}^{\epsilon}[\phi]$
vanishes as $\epsilon\downarrow0$ by \cref{eq:latticeerror}. Furthermore, along
$\delta=c\epsilon^3$ the ratio $\epsilon/\delta=(c\epsilon^2)^{-1}$ diverges,
so the localization error in \cref{lem:localization} decays faster than any
power of $\epsilon$. The remaining continuum difference is governed by
\cref{eq:D2asymptotic}, whose leading term $30\delta\epsilon^{-3}$ converges to
$30c$ while all subleading terms vanish as $\epsilon\downarrow0$.
\end{proof}

Proposition~\ref{prop:counterexample} demonstrates that a single fixed test
function in $C_c^\infty(\R)$ saturates the continuum error scale
$\delta\epsilon^{-3}$ in \cref{thm:joint}. In particular, although the
trajectory $\delta=c\epsilon^3$ satisfies $\delta/\epsilon\to0$, subtracting
the common counterterm \cref{eq:commoncounterterm} still leaves a finite,
path-dependent shift of $30c$ in the renormalized alternating-cycle amplitude
under the lattice scaling hypothesis of the proposition.

\begin{table}[t]
\centering
\begin{tabular}{c c}
\toprule
$\epsilon$ &
$(\Ical_{\epsilon^4,\infty,\mathrm a}^{\epsilon}[\xi^2]
-\Ical_{0,\infty,\mathrm a}^{\epsilon}[\xi^2])/\epsilon$\\
\midrule
$0.1$ & $26.7300853675$\\
$0.05$ & $28.3264479092$\\
$0.025$ & $29.1527563758$\\
$0.0125$ & $29.5736482349$\\
$0.00625$ & $29.7861261514$\\
\bottomrule
\end{tabular}
\caption{Numerical quadrature of the exact difference \eqref{eq:quadraticexact}
along the trajectory $\delta=\epsilon^4$. The rescaled discrepancy converges
linearly to the analytical coefficient $30$.}\label{tab:rate}
\end{table}

\section{Conclusions}\label{sec:discussion}
By regulating all polarization channels with a common lower cutoff on the total
proper time, we have established a rigorous quantitative comparison between
near-null spacelike Maxwell loop integrals and their null light-front
counterparts as functionals of a longitudinal momentum weight. Retaining
external sources prior to eliminating the constrained longitudinal gauge field
uniquely fixes both the induced nonlocal Schur interactions and the accompanying
functional determinant. The full covariant chiral numerators then reduce each
connected four-cycle to an explicit eighth-order Gaussian differential operator
acting on the longitudinal test function.

Our main convergence estimate, \cref{thm:joint}, simultaneously controls the
continuum near-null tilt error and the longitudinal lattice discretization
error uniformly on bounded subsets of $C_b^8(\R)$. In doing so, it delineates
the joint scaling regime \cref{eq:scalings} within which a single universal
counterterm subtraction yields identical renormalized finite parts. At the same
time, our explicit integration-by-parts analysis (\cref{thm:residue}) reveals
that the longitudinal logarithmic divergence of the alternating cycle acquires
two endpoint Dirac masses $3\delta_0+3\delta_1$ from third-order boundary jets,
whereas the internal interface terms in the contact cycles cancel completely.
Finally, the localized counterexample in \cref{prop:counterexample} proves that
the continuum tilt scaling $\delta\epsilon^{-3}$ is sharp, producing an
explicit finite discrepancy of $30c$ in the alternating cycle along
$\delta=c\epsilon^3$ with $M^2\delta^3\epsilon\to\infty$.

Taken together, these results specify the precise distributional counterterms
and endpoint matching conditions that any light-front or worldsheet
discretization must satisfy to reproduce the covariant renormalized four-point
correlator of Maxwell composite operators. While our weighted analysis was
carried out for collinear spacelike momenta on a fixed ultraviolet proper-time
window, the unweighted parameter representation in \cref{app:finite} provides a
complementary formula for the full proper-time integral at general
nonexceptional Euclidean momenta. Extending these distributional matching
techniques to non-Abelian gauge theories and interacting light-front
Hamiltonians remains an important direction for future investigation.

\clearpage
\appendix

\section{Explicit contact-cycle coefficients}\label{app:contact}
Evaluating the parameter integrals in \cref{eq:bdef} over the left subinterval
$0\le v\le1$ yields the five polynomial coefficients
\begin{align}
b_0^<&=\tfrac32v^2
(210v^4-720v^3+775v^2-264v+19),\nonumber\\
b_1^<&=\tfrac12v^2(v-1)
(630v^4-2040v^3+1980v^2-508v+21),\nonumber\\
b_2^<&=\tfrac1{12}v^2
(1134v^6-5724v^5+11115v^4-10176v^3\nonumber\\*
&\hspace{10em}+4230v^2-586v+12),\label{eq:contactcoefs}\\
b_3^<&=\tfrac1{24}v^3(v-1)
(252v^5-1224v^4+2292v^3-2004v^2+753v-64),\nonumber\\
b_4^<&=\tfrac1{48}v^4(v-1)^2
(3v^2-6v+4)(6v^2-16v+11).\nonumber
\end{align}
On the right subinterval $1\le v\le2$, the corresponding polynomials are
related to $b_r^<$ by reflection symmetry across $v=1$:
\begin{equation}\label{eq:breflection}
b_r^>(v)=(-1)^r b_r^<(2-v).
\end{equation}
Applying the integration-by-parts boundary formula \cref{eq:boundaryformula} to
\eqref{eq:contactcoefs} and \eqref{eq:breflection} on their respective
subintervals gives
\begin{equation}
\int_0^1\sum_{r=0}^4b_r^<(v)\phi^{(r)}(v)\,\dd v
=8\int_0^1\phi(v)\,\dd v+\tfrac14\phi'(1),
\end{equation}
\begin{equation}
\int_1^2\sum_{r=0}^4b_r^>(v)\phi^{(r)}(v)\,\dd v
=8\int_1^2\phi(v)\,\dd v-\tfrac14\phi'(1).
\end{equation}
Adding the two expressions cancels the interface derivative $\pm\frac14\phi'(1)$
and implies that for every integer moment $m\ge0$,
\begin{equation}
\mathfrak R_{\mathrm a}[\xi^m]
=\frac8{m+1}+3+3\one_{m=0},\qquad
\mathfrak R_{\mathrm c}[\xi^m]
=\frac{8\,2^{m+1}}{m+1}.
\end{equation}

\section{Finite parts at general Euclidean momenta}\label{app:finite}
At general nonexceptional Euclidean external momenta, the unweighted correlator
regulated by a common cutoff on the total proper time admits a closed
Feynman-parameter representation over the full interval $T\in[\varepsilon,\infty)$.
Writing the edge momenta as $r_e=\ell+q_e$ and edge proper times as
$\ell_e=T\alpha_e$ on the three-simplex $\Delta_3$, we define
\begin{equation}
\bar q=\sum_e\alpha_eq_e,\qquad
v_e=q_e-\bar q,\qquad
\mathcal F=\sum_e\alpha_eq_e^2-\bar q^2.
\end{equation}
In terms of the shifted loop momentum $x=\ell+\bar q$, the alternating-cycle
numerator reads
\begin{equation}
\Npol(x)=\tr\left[
\mathbb N(x+v_1)\mathbb N(x+v_2)^t
\mathbb N(x+v_3)\mathbb N(x+v_4)^t\right],
\end{equation}
while for a contact cycle it takes the form
\begin{equation}
\Npol(x)=|x+v_2|^2|x+v_4|^2
\tr\left[\mathbb N(x+v_1)\mathbb N(x+v_3)^t\right].
\end{equation}
Setting
\begin{equation}
M_j=\frac{\Box_x^j\Npol(0)}{4^j j!},\qquad 0\le j\le4,
\qquad
R=M_2-\mathcal F M_3+\tfrac12\mathcal F^2M_4,
\end{equation}
the unweighted amplitude integrated over the semi-infinite proper-time interval
$T\in[\varepsilon,\infty)$ evaluates to
\begin{equation}\label{eq:incompletegamma}
\frac1{576\pi^2d_G}\int_{\Delta_3}\dd^3\alpha
\sum_{j=0}^4 M_j\mathcal F^{j-2}
\Gamma(2-j,\varepsilon\mathcal F),
\end{equation}
where $\varepsilon=\ell_{\mathrm{UV}}$ denotes the dimensionful proper-time
cutoff (related to the dimensionless cutoff in the main text by
$\epsilon=Q^2\varepsilon$), and the overall normalization matches
\cref{eq:physicalprefactor}.

Subtracting the divergent counterterm integrand
\begin{equation}
\frac{M_4}{2\varepsilon^2}
+\frac{M_3-\mathcal F M_4}{\varepsilon}
-R\,[\log(\varepsilon\mu^2)+\gamma_E]
\end{equation}
under the simplex integral and taking $\varepsilon\downarrow0$ yields the
renormalized Euclidean amplitude
\begin{equation}\label{eq:finitefull}
\frac1{576\pi^2d_G}\int_{\Delta_3}\dd^3\alpha
\left[
\frac{M_0}{\mathcal F^2}+\frac{M_1}{\mathcal F}
-\mathcal F M_3+\frac34\mathcal F^2M_4
-R\log\frac{\mathcal F}{\mu^2}
\right].
\end{equation}
Pointwise for $\mathcal F>0$, \cref{eq:finitefull} follows immediately from the
small-argument expansion of the incomplete gamma function
$\Gamma(2-j,\varepsilon\mathcal F)$. To justify interchanging the limit
$\varepsilon\downarrow0$ with the simplex integration, write
\[
\mathcal F=\sum_{e<f}\alpha_e\alpha_f|q_e-q_f|^2.
\]
When the external shifts $q_e$ vary over a compact Euclidean domain with
pairwise separations $|q_e-q_f|$ bounded away from zero, $\mathcal F$ is
strictly positive away from the four vertices of $\Delta_3$ and vanishes
linearly with the distance to each vertex. Because the simplex has dimension
three, $\mathcal F^{-2}$ and $\log\mathcal F$ are integrable over $\Delta_3$.
Furthermore, the Taylor remainder of the subtracted proper-time integrand on
$0<T<1$ is uniformly bounded across $\Delta_3$, while the infrared tail
$T\ge1$ is dominated by $C(1+\mathcal F^{-2}+|\log\mathcal F|)$. Dominated
convergence therefore justifies taking $\varepsilon\downarrow0$ inside the
integral and guarantees uniform convergence on compact nonexceptional momentum
sets.

Note that the full-line subtraction in \cref{eq:finitefull} differs from the
fixed-window subtraction \cref{eq:commoncounterterm} by explicit finite local
terms (such as the Euler--Mascheroni constant $\gamma_E$) and by the infrared
proper-time integral over $T\in(1,\infty)$. While standard local heat-kernel
expansions \cite{Osborn2003} organize such unweighted source-local finite
shifts, our fixed-window formulation in the main text retains the longitudinal
test function $\phi$ throughout the joint limiting comparison.

\section{The fourth-order source determinant}\label{app:determinant}
Within any common finite-dimensional Gaussian regularization, we can decompose
the source-dependent kinetic Hessian into transverse and longitudinal blocks:
\begin{equation}\label{eq:Hblock}
\mathbb H=\begin{pmatrix}T_0+L&C^t\\C&K_0+V\end{pmatrix},
\end{equation}
where $L,C,V$ are homogeneous of degree one in the external sources and
$G=K_0^{-1}$ denotes the free longitudinal inverse on the nonzero longitudinal
subspace. Factoring out the longitudinal block via the Schur complement gives
\[
\det\mathbb H=\det(K_0+V)
\det\bigl(T_0+L-C^t(K_0+V)^{-1}C\bigr).
\]
Expanding $(K_0+V)^{-1}=G(1+VG)^{-1}$ in powers of the source insertion $V$, we
define the effective transverse vertices of source orders one through four:
\begin{align}
U_1&=L, & U_2&=-C^tGC,\\
U_3&=C^tGVGC, & U_4&=-C^tGVGVGC,
\end{align}
and set $A_r=T_0^{-1}U_r$. Extracting the fourth-order homogeneous source term
of $\Tr\log(1+\sum_{r=1}^4A_r)$ yields
\[
\Tr\left(A_4-A_1A_3-\tfrac12A_2^2
+A_1^2A_2-\tfrac14A_1^4\right),
\]
where cyclicity of the operator trace has been used to combine distinct
orderings of noncommuting source matrices. Combining this Schur-complement
expansion with the fourth-order expansion of $\log\det(1+GV)$, we find that the
complete fourth-order coefficient of the effective action
$-\frac12d_G\log\det\mathbb H$ is given by
\begin{equation}\label{eq:schurfour}
d_G\Tr\left[
\tfrac18A_1^4-\tfrac12A_1^2A_2+\tfrac14A_2^2
+\tfrac12A_1A_3-\tfrac12A_4+\tfrac18(GV)^4
\right].
\end{equation}
Here the final term $\frac18d_G\Tr[(GV)^4]$ represents the purely longitudinal
contraction cycle generated by $\det(K_0+V)$. In the unified three-channel
propagator formalism of \cref{eq:complete,eq:properthree}, this contribution is
automatically generated by the product of four third-channel instantaneous
entries. Thus, the block-determinant decomposition \eqref{eq:schurfour} and the
three-channel trace provide two algebraically equivalent ways of accounting for
the purely longitudinal loop exactly once. Under the total proper-time
regularization \cref{eq:properthree}, every term in \eqref{eq:schurfour}
retains all four edge proper-time parameters prior to integration.

\section*{Data and code availability}
The supplementary material contains the symbolic polynomial coefficients and
high-precision numerical quadrature data reported in this paper. With Python
3.10 or later, SymPy 1.14.0, and mpmath 1.3.0, running
\texttt{python code/reproduce.py} from the supplementary directory regenerates
\texttt{data/coefficients.json} and \texttt{data/limit\_values.csv}.
The scripts verify the Gaussian differential reductions and covariance
identities, and test the fourth-order block-determinant expansion on exact
matrix examples.

\section*{Declaration of AI assistance}
Large language models were used for proofreading, language editing, and
assistance with checking calculations and proofs during preparation of this
manuscript.


\begin{thebibliography}{1}

\bibitem{HellermanPolchinski1999}
Simeon Hellerman and Joseph Polchinski.
\newblock Compactification in the lightlike limit.
\newblock {\em Physical Review D}, 59:125002, 1999.
\newblock \doi{10.1103/PhysRevD.59.125002}. \arxiv{hep-th/9711037}.

\bibitem{Harindranath2000}
A.~Harindranath, L.~Martinovi{\v{c}}, and J.~P. Vary.
\newblock Compactification near and on the light front.
\newblock {\em Physical Review D}, 62:105015, 2000.
\newblock \doi{10.1103/PhysRevD.62.105015}. \arxiv{hep-th/9912085}.

\bibitem{BassettoDePol2007}
A.~Bassetto and G.~{De Pol}.
\newblock Super-{Yang--Mills} {$\mathcal N=4$} theory in light-cone gauge and
  the ``bridge'' identities.
\newblock {\em Physical Review D}, 77:045001, 2008.
\newblock \doi{10.1103/PhysRevD.77.045001}. \arxiv{0705.4414}.

\bibitem{AcerbiBassetto1994}
C.~Acerbi and A.~Bassetto.
\newblock Renormalization of gauge invariant composite operators in light-cone
  gauge.
\newblock {\em Physical Review D}, 49:1067--1076, 1994.
\newblock \doi{10.1103/PhysRevD.49.1067}. \arxiv{hep-th/9308006}.

\bibitem{Osborn2003}
Hugh Osborn.
\newblock Local couplings and {$SL(2,\mathbb R)$} invariance for gauge theories
  at one loop.
\newblock {\em Physics Letters B}, 561:174--182, 2003.
\newblock \doi{10.1016/S0370-2693(03)00385-X}. \arxiv{hep-th/0302119}.

\bibitem{Vassilevich2003}
D.~V. Vassilevich.
\newblock Heat kernel expansion: User's manual.
\newblock {\em Physics Reports}, 388:279--360, 2003.
\newblock \doi{10.1016/j.physrep.2003.09.002}. \arxiv{hep-th/0306138}.

\bibitem{McCartorRobertson1995}
Gary McCartor and David~G. Robertson.
\newblock The {Mandelstam--Leibbrandt} prescription in light-cone quantized
  gauge theories.
\newblock {\em Zeitschrift f{\"u}r Physik C}, 68:345--351, 1995.
\newblock \doi{10.1007/BF01566681}. \arxiv{hep-th/9501107}.

\bibitem{Thorn2002}
Charles~B. Thorn.
\newblock A worldsheet description of planar {Yang--Mills} theory.
\newblock {\em Nuclear Physics B}, 637:272--292, 2002.
\newblock Erratum: Nuclear Physics B 648 (2003), 457.
  \doi{10.1016/S0550-3213(02)00461-3}. \arxiv{hep-th/0203167}.

\bibitem{BrunettiFredenhagen2000}
Romeo Brunetti and Klaus Fredenhagen.
\newblock Microlocal analysis and interacting quantum field theories:
  Renormalization on physical backgrounds.
\newblock {\em Communications in Mathematical Physics}, 208:623--661, 2000.
\newblock \doi{10.1007/s002200050004}. \arxiv{math-ph/9903028}.

\end{thebibliography}
\end{document}